\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{booktabs}
\usepackage{algorithm}
\usepackage[noEnd=true,indLines=true]{algpseudocodex}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\algrenewcommand\algorithmicrequire{\textbf{Input}\enspace}
\newcommand{\Implementation}{\Statex\makebox[\algorithmicindent]{$\blacktriangleright$}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Pa}{\mathcal P}
\newcommand{\Ca}{\mathcal C}
\newcommand{\X}{\mathcal X}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pp}[1]{[#1]_+}
\newcommand{\Lag}{\mathcal L}
\newcommand{\dist}{\mathcal D}
\DeclareMathOperator*{\argmin}{arg\,min}
\allowdisplaybreaks[2]

\title{Mixed Packing and Covering LPs in $\widetilde O(N/\varepsilon)$ Time}
\author{%
  \begin{tabular}{@{}c@{\qquad}c@{}}
    Vladimir Kolmogorov & Asaf Lev-Ran\\
    \small\href{mailto:vnk@ist.ac.at}{\texttt{vnk@ist.ac.at}} &
    \small\href{mailto:Asaf.Lev-Ran@ist.ac.at}{\texttt{Asaf.Lev-Ran@ist.ac.at}}\\[0.3em]
    \multicolumn{2}{c}{\normalsize Institute of Science and Technology Austria}
  \end{tabular}}
\hypersetup{pdftitle={A Deterministic Algorithm for Mixed Packing and Covering LPs},pdfauthor={Vladimir Kolmogorov and Asaf Lev-Ran}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Given a feasible mixed packing and covering LP with nonnegative data,
we present a deterministic algorithm that meets every covering demand
and violates each packing bound by a factor of at most $1+\eps$.
For a matrix with $m$ rows, $n$ columns and $N$ nonzeros, the algorithm
uses $O(\log^3(m+n)/\eps)$ products with the matrix or its transpose, including
preprocessing. On explicit sparse input the total work is
$O((N/\eps)\log^3(2N))$.
Earlier deterministic work bounds for mixed LPs include
$\widetilde O(N/\eps^2)$ [Young 2014] and
$\widetilde O(Nw/\eps)$ [Boob, Sawlani, and Wang 2019], where $w$
is the maximum number of nonzeros in a row.
Our algorithm takes one primal--dual mirror descent step per
iteration, using two forward and two transpose products.
\end{abstract}

\begin{quote}
\footnotesize
\textbf{AI Disclosure}\quad
ChatGPT and Codex were used to develop the algorithm, derive the proofs,  and draft
the manuscript. The authors have made an effort to improve the presentation.
They have not verified the proofs yet.
\end{quote}

\section{Introduction}

Consider a feasible system
\begin{equation}\label{eq:original}
                   Px\le b,\qquad Cx\ge d,\qquad x\ge0
\end{equation}
with nonnegative data and an accuracy parameter $\eps\in(0,1/10]$.
Let $m,n,N\ge1$ be the numbers of rows, columns and nonzeros of the
matrix $M$ obtained by stacking $P$ and $C$.
The same vector must satisfy both systems. Increasing a variable to meet
a covering demand may violate several packing constraints. Even a system
of equations with nonnegative data is a special case, obtained by
taking $P=C$ and $b=d$.

In the \emph{matrix--vector model} we know the dimensions, the row types
and the right-hand sides. We access $M$ only through products $Mv$ and
$M^\top u$ for vectors of our choice. On \emph{explicit sparse input} we
can enumerate the nonzeros with their indices in $O(N)$ work, access
$b,d$ by row index and return a sparse vector with omitted coordinates
set to zero. We count exact real arithmetic, comparisons, logarithms and
exponentials at unit cost. Logarithms are natural unless indicated otherwise.

\begin{theorem}\label{thm_main}
If~\eqref{eq:original} is feasible and $0<\eps\le1/10$, a deterministic algorithm returns $x$ satisfying
\[
               Px\le(1+\eps)b,\qquad Cx\ge d,\qquad x\ge0 .
\]
It uses $O(\log^3(m+n)/\eps)$ products by $M$ or $M^\top$ and
$O((m+n)\log^3(m+n)/\eps)$ further operations, including the reduction
of general inputs. On explicit sparse input the total work is
$O((N/\eps)\log^3(2N))$.
\end{theorem}

With row and column lists the parallel depth is $O(\log^4(2N)/\eps)$.
The logarithmic factors are independent of $\eps$ and of the entry
magnitudes. Without a feasibility promise the algorithm can also return
a certificate of infeasibility (Appendix~\ref{sec:certificate}).
Appendix~\ref{precision} gives a version using $O(b_0+\log((m+n)/\eps))$
bits per number for $b_0$-bit rational inputs.

\paragraph{Related work.}
Koufogiannakis and Young~\cite{koufogiannakis_young} obtained
$O(N+(m+n)\log(m+n)/\eps^2)$ work for a packing LP and its covering
dual. Allen-Zhu and Orecchia~\cite{allen_zhu_orecchia} and Wang, Rao,
and Mahoney~\cite{wang_rao_mahoney} achieved $\widetilde O(N/\eps)$
work for pure packing and pure covering, respectively.

For explicit mixed LPs, Young~\cite{young} gave a deterministic
$O(N\log(2m)/\eps^2)$-time algorithm. Quanrud~\cite{quanrud} gave a
variant using line search. Chekuri and Quanrud~\cite[Open Question~1.1]{chekuri_quanrud}
asked for $\widetilde O(N+(m+n)/\eps^2)$ or $\widetilde O(N/\eps)$ time
for mixed LPs. Theorem~\ref{thm_main} achieves the second bound deterministically.
Objois and Vladu~\cite[Theorem~12]{objois_vladu} used adaptive sparsification.
Their row in Table~\ref{tab:work} uses Young's solver on all packing
rows and $\widetilde O(n/\eps)$ covering rows in each of
$\widetilde O(1/\eps)$ rounds.

\begin{table}[t]
\centering
\small
\caption{Matrix access, product counts and work on sparse inputs at accuracy
$\eps$, up to logarithmic factors. D and R denote deterministic and randomized algorithms.}
\label{tab:work}
\medskip
\setlength{\tabcolsep}{2.5pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllccl@{}}
\toprule
\textbf{Reference} & \textbf{Problem} & \textbf{Model} & \textbf{D/R} & \textbf{Products} & \textbf{Work} \\
\midrule
Koufogiannakis and Young~\cite{koufogiannakis_young} & Packing + dual & Explicit & R & --- & $N+(m+n)/\eps^2$ \\
Allen-Zhu and Orecchia~\cite{allen_zhu_orecchia} & Pure packing & Explicit & R & --- & $N/\eps$ \\
Allen-Zhu and Orecchia~\cite{allen_zhu_orecchia} & Pure covering & Explicit & R & --- & $N/\eps^{3/2}$ \\
Wang, Rao, and Mahoney~\cite{wang_rao_mahoney} & Pure covering & Explicit & R & --- & $N/\eps$ \\
Diakonikolas and Kornowski~\cite{diakonikolas_kornowski} & Packing + dual & MV & D & $1/\eps$ & $N/\eps$ \\
\midrule
Young (2014)~\cite{young} & Mixed & Explicit & D & --- & $N/\eps^2$ \\
Chekuri and Quanrud~\cite{chekuri_quanrud} & Mixed & Explicit & R & --- & $N/\eps+m/\eps^2+n/\eps^3$ \\
Quanrud~\cite{quanrud} & Mixed & Explicit & D & --- & $N/\eps^2$ \\
Objois and Vladu~\cite{objois_vladu} & Mixed & Explicit$^\dagger$ & R & --- & $N_C/\eps+N_P/\eps^3+nw_C/\eps^4$ \\
\midrule
Young (2001)~\cite{young_parallel} & Mixed & MV$^\ast$ & D & $1/\eps^4$ & $N/\eps^4$ \\
Mahoney et al.~\cite{mahoney_rao_wang_zhang} & Mixed & MV$^\ast$ & D & $1/\eps^3$ & $N/\eps^3$ \\
Boob, Sawlani, and Wang~\cite{boob_sawlani_wang} & Mixed & MV$^\dagger$ & D & $w/\eps$ & $Nw/\eps$ \\
\textbf{This work} (Theorem~\ref{thm_main}) & Mixed & MV & D & $\boldsymbol{1/\eps}$ & $\boldsymbol{N/\eps}$ \\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}
\footnotesize
\raggedright
\textit{Explicit} allows entry access. \textit{MV} allows only $Mv$ and $M^\top u$. A dash means no product bound is stated.\par
Here $w,w_C$ are the maximum row sparsities of $M,C$, respectively, and $N_P,N_C$ count the nonzeros in $P,C$.\par
$^\ast$~Column sums replace column maxima at initialization.
\quad $^\dagger$~Unit right-hand sides, entries in $[0,1]$ and $x\in[0,1]^n$.
\end{minipage}
\end{table}

The parallel algorithms of Young~\cite[Fig.~3, Lemma~7]{young_parallel}
and Mahoney, Rao, Wang, and Zhang~\cite[Alg.~1, Lemmas~8 and~10]{mahoney_rao_wang_zhang}
can use $O(1)$ products per iteration by assigning zero weight to deleted rows.
For the starred bounds in Table~\ref{tab:work}, first remove forced and
free columns and scale to unit right-hand sides as in Section~\ref{sec:general}.
Writing $P$ for the remaining row-scaled packing matrix, initialize
$x_j^0=1/(n(P^\top\one)_j)$ in place of $1/(n\max_i P_{ij})$.
Since $\max_i P_{ij}\le(P^\top\one)_j\le m\max_i P_{ij}$, this preserves
$Px^0\le\one$ and adds at most $\log m$ to the upper bound on
$\log(x_j^t/x_j^0)$ used in each proof.

Boob, Sawlani, and Wang~\cite{boob_sawlani_wang} used Sherman's area
convexity framework~\cite{sherman} to obtain $\widetilde O(w/\eps)$
products on the inputs marked $^\dagger$. A single dense row gives $w=n$.
Their reduction for general inputs truncates individual covering
entries~\cite[Appendix~B]{boob_sawlani_wang}.

Diakonikolas and Kornowski~\cite[Section~5]{diakonikolas_kornowski}
asked whether their work and depth bounds for packing and its covering
dual extend to mixed LPs. Theorem~\ref{thm_main} gives an affirmative answer.

\paragraph{Our approach.}
Consider a packing row with $n$ unit coefficients and load $S=\sum_j x_j$.
Adding $\delta$ to every variable increases the load by $n\delta$.
Increasing every variable by a fraction $\delta$ increases it by only
$\delta S$. We want to control relative changes of the variables while
updating all of them at once.

We assign a price $r_i$ to each row. For a scaled constraint matrix $A$,
we represent $x_j$ by the score
\[
              a_j=\bigl(1+(A^\top r)_j\bigr)x_j^{-1/k},
              \qquad k=\Theta(\log(m+n)).
\]
For fixed prices, $\partial\log x_j/\partial a_j=-k/a_j$.
At a given $x_j$, a larger $(A^\top r)_j$ therefore reduces the
effect of an additive change in the score. We choose a
joint regularizer for the decisions and the row multipliers whose
gradient is exactly $(-a,\log r)$. One primal--dual mirror descent step uses a
single gradient evaluation to update both $a$ and $\log r$.
Given $A^\top r$, we recover the decisions coordinatewise.

How do the prices give the guarantee on the output? For a constraint
with signed violation $\sigma_i$, the update ensures that $\log r_i$
increases by at least $\gamma_i\sigma_i$, where $\gamma_i>0$ is fixed.
Thus a bound on the final prices controls the average violation.
We use small $\gamma_i$ on covering rows with large initial loads.
We give the initial point extra weight in the average, using the
surplus on precisely these rows to compensate for the smaller steps.

To bound the prices we add two terms to the Bregman divergence to
a saddle point. The first cancels the error linear in the change of
each row load. This cancellation lets us update decisions and prices
simultaneously. The second keeps packing loads below four. We bound
increases in each variable and use the divergence to handle large
decreases. Covering loads can be arbitrarily large.

\section{The algorithm}\label{sec:algorithm}

We first solve a normalized problem with a nonnegative matrix $A$
having at most $m$ rows and at most $n$ columns. Its packing and
covering parts $P_0,C_0$ have disjoint row sets $\Pa,\Ca$.
Put $d_P=|\Pa|\ge1$. We assume
\begin{equation}\label{norm}
  P_0^\top\one=d_P\one,\qquad
  P_0 z\le\one,\quad C_0 z\ge\one,\quad z\ge0
  \quad\text{for some } z .
\end{equation}
Thus $\one^\top x$ equals the mean packing load of $x$. In particular
$\one^\top z\le1$ and every packing row sum is at most $mn$.
Section~\ref{sec:general} obtains this normalization with three products
by $M$ or $M^\top$.

\subsection{From violations to prices}

Let $S_i=A_i x$ be the load of row $i$. Use $s_i=1$ for packing and
$s_i=-1$ for covering. Write $\pp t=\max\{0,t\}$ and define
\begin{equation}\label{loss}
 \sigma_i=s_i(S_i-1),\qquad v_i=\pp{1+\sigma_i},\qquad
 \psi_i=\tfrac12(v_i^2-1).
\end{equation}
The loss $\psi_i$ dominates $\sigma_i$ and has the same sign.
Its derivative $\dot\psi_i=s_i v_i$ with respect to the load is
$1$-Lipschitz. In particular it vanishes on covering rows of load
at least two. The quadratic term gives the identity
\begin{equation}\label{slack}
 \dot\psi_i(S_i-1)-\psi_i=\tfrac12(v_i-1)^2 .
\end{equation}
For packing rows we add a penalty $W_i(S)=W(S)=4(\pp{S-2}/2)^{4k}$.
It vanishes up to load two and equals four at load four. For covering
rows we put $W_i(S)=0$.

We use the following parameters, initial decisions $x^0$ and initial prices $r^0$.
\begin{equation}\label{eq:parameters}
\begin{aligned}
 k&=\max\{5,\lceil\log_2(8mn)\rceil\}, & R&=2^k, &\alpha&=1-1/k,\\
 \eta&=1/(16k)^2, & H&=2k/\eta, & T&=\lceil 8H/\eps\rceil,\\
 x^0&=\one/R,\quad c_i=1+A_i x^0, & \gamma_i&=\eta/c_i, & r_i^0&=1/(R^2 c_i).
\end{aligned}
\end{equation}
We update each price $r_i$ to $q_i$ by the rule
\begin{equation}\label{price}
 q_i=\frac{r_i}{1-\gamma_i\psi_i},\qquad
 \log(q_i/r_i)=-\log(1-\gamma_i\psi_i)\ge\gamma_i\sigma_i .
\end{equation}
The analysis will show that the denominators stay positive.

\paragraph{Choice of step size.}
Each of the three factors of $k$ in $T$ has a different origin.
Inverting the score raises a ratio to the $k$th power, giving a
relative growth bound of $O(k\eta)$ on each variable (Lemma~\ref{move}).
To control the $4k$th power in the penalty we keep this growth of
order $1/k$ (Lemma~\ref{wall}). This gives $\eta=\Theta(1/k^2)$.
The final factor comes from the bound $\log(r_i^T/r_i^0)\le2k$
used in averaging.

\subsection{One primal--dual mirror descent step}

Let $\X=\{x\ge0:P_0x\le5\one\}$ and
$\phi_i(S_i)=-\log(1-\gamma_i\psi_i(S_i))$.
On $\X$ we have $\psi_i\le12$, so $\phi_i$ is an increasing convex
function of the convex loss $\psi_i$. The constraint $\phi_i\le0$
is equivalent to the original row constraint.
For $x\in\X$ and row multipliers $p\ge0$ use the Lagrangian
\begin{equation}\label{lag}
 \Lag(x,p)=\sum_i p_i\phi_i(S_i)+\sum_{i\in\Pa}\int_0^{S_i} W(t)\,dt .
\end{equation}
It is convex in $x$ and linear in $p$. Each feasible $z$ gives a saddle
point $(z,0)$ since $\Lag(z,p)\le0=\Lag(z,0)\le\Lag(x,0)$.

Powers, quotients and products denoted by $\odot$ act coordinatewise.
Set $g(0)=0$ and, for $x>0$, define
\begin{equation}\label{geom}
 g(x)=x^\alpha/\alpha,\qquad u(x)=g'(x)=x^{-1/k},\qquad
 B(x)=c+A g(x),\qquad D(r)=\one+A^\top r .
\end{equation}
We want row $i$ to contribute $-r_i\nabla B_i(x)$ to the decision
gradient of the regularizer. Differentiating $-p_i\log B_i(x)$ does
exactly this if $r_i=p_i/B_i(x)$. On $x,p\ge0$ use
\begin{equation}\label{reg}
 \Omega(x,p)=\sum_i p_i\big(\log(p_i/B_i(x))-1\big)-\one^\top g(x),
 \qquad 0\log 0=0 .
\end{equation}
For $Z=(x,p)>0$ this gives
\begin{equation}\label{grad}
 \nabla\Omega(Z)=(-a,\log r),\qquad
 r=p/B(x),\qquad a=D(r)\odot u(x).
\end{equation}
The regularizer is strictly convex. Each summand in~\eqref{reg} equals
$\sup_{t\in\mathbb R}\{t p_i-e^t B_i(x)\}$, which is convex by concavity
of $g$. Their sum is strictly convex in $p$ for fixed $x$, and the
last term is strictly convex in $x$.

Write $\dist_\Omega(V,Z)=\Omega(V)-\Omega(Z)-\ip{\nabla\Omega(Z)}{V-Z}$.
For $G(Z)=(\nabla_x\Lag(Z),-\nabla_p\Lag(Z))$, the unit mirror
descent step~\cite[Section~3]{mertikopoulos_et_al} is
\[
 Z'=\argmin_{V=(y,p'),\,y\in\X,\,p'\ge0}
       \big\{\ip{G(Z)}{V-Z}+\dist_\Omega(V,Z)\big\}.
\]
Solve $\nabla\Omega(Z')=\nabla\Omega(Z)-G(Z)$ directly, writing
$Z'=(y,q\odot B(y))$. Lemma~\ref{move} ensures that the solution
is positive and lies in the domain, hence is the unique minimizer.
The price update is~\eqref{price}. Moreover,
\[
 p_i\dot\phi_i(S_i)=\frac{\gamma_i r_i B_i(x)}{1-\gamma_i\psi_i}\,s_i v_i
                     =\gamma_i q_i B_i(x)s_i v_i .
\]
Thus both gradients are evaluated at $Z$, even though $q_i$ appears
in the formula for $\nabla_x\Lag$. In Algorithm~\ref{solver}, each line
marked $\blacktriangleright$ implements the preceding numbered step.
We keep $p$ implicit.

\begin{algorithm}[H]
\caption{Primal--dual mirror descent for the normalized problem}\label{solver}
\begin{algorithmic}[1]
 \Require Products by $A,A^\top$, row types, $\eps$ and dimension bounds $m,n$
 \State Initialize by~\eqref{eq:parameters}, using $S^0\gets Ax^0$
 \State $r\gets r^0$, \quad $D\gets\one+A^\top r$, \quad $a\gets 2D$, \quad $X\gets Hx^0$
 \For{$t=0,\dots,T-1$}
  \State Recover $Z$ from $\nabla\Omega(Z)=(-a,\log r)$
  \Implementation $\rho\gets D/a$, \quad $x\gets\rho^k$, \quad
      $S\gets Ax$, \quad $B\gets c+A(\rho^{k-1})/\alpha$
  \State $\log q\gets\log r+\nabla_p\Lag(Z)$
  \Implementation $v_i\gets\pp{1+s_i(S_i-1)}$, \qquad
          $q_i\gets r_i/(1-\gamma_i(v_i^2-1)/2)$
  \State $a'\gets a+\nabla_x\Lag(Z)$
  \Implementation $w_i\gets\gamma_i q_i B_i s_i v_i+W_i(S_i)$, \qquad
      $a'\gets a+A^\top w$
  \State $D\gets\one+A^\top q$, \quad $a\gets a'$, \quad $r\gets q$, \quad $X\gets X+x$
 \EndFor
 \State \Return $\bar x=X/(T+H)$
\end{algorithmic}
\end{algorithm}

The forward products can run in parallel, followed by the two transpose
products in parallel. In the first iteration reuse $S^0$ and take
$B(x^0)=c+2S^0/\alpha$. Including initialization, this gives $2T-1$
forward and $2T+1$ transpose products, hence $4T$ in total.
Each iteration takes $O(m+n)$ further operations and $O(m+n)$
auxiliary space. All powers in the loop have integer exponents at most
$4k$. They take constant time using logarithms and exponentials on
positive bases, or $O(\log k)$ arithmetic operations by repeated squaring.
Doubling finds $k,R$, and doubling followed by binary search finds $T$
in $O(\log(2T))$ operations.

\section{Analysis}\label{sec:analysis}

\subsection{The output and the potential}

We first reduce the proof of correctness to a bound on prices.
Suppose the steps are well defined and $c^\top r^T\le8$.
Summing~\eqref{price} over the decisions before each update gives
\[
  \sum_{t=0}^{T-1}\sigma_i(x^t)
       \le\frac{\log(r_i^T/r_i^0)}{\gamma_i}
       \le\frac{\log(8R^2)}{\gamma_i}\le Hc_i ,
\]
where $(2k+3)\log 2\le2k$ for $k\ge5$.
The factor $c_i$ can be arbitrarily large. This is where the extra
weight $H$ on $x^0$ enters. On a covering row
$c_i+\sigma_i(x^0)=2$, and on a packing row
$c_i+\sigma_i(x^0)=2S_i^0\le2$ since $S_i^0\le mn/R$.
By affinity,
\begin{equation}\label{average}
 \sigma_i(\bar x)=
 \frac{H\sigma_i(x^0)+\sum_{t=0}^{T-1}\sigma_i(x^t)}{T+H}
 \le\frac{2H}{T+H}\le\frac{\eps}{4}.
\end{equation}

To bound the prices, let $h_z(x)$ be the tangent to $g$ at $x$
evaluated at a comparison point $z\ge0$. Coordinatewise,
\[
 h_z(x)=g(x)+(z-x)\odot u(x)=z\odot u(x)+x^\alpha/(k-1).
\]
Using~\eqref{grad}, the Bregman divergence to $(z,0)$ up to an
additive constant is
\[
 F_z(x,r)=\dist_\Omega((z,0),Z)+\one^\top g(z)
          =\ip{D(r)}{h_z(x)}+c^\top r .
\]
Our potential is
\begin{equation}\label{pot}
 \Phi_z(x,r)=F_z(x,r)+\sum_i\gamma_i r_i B_i(x)\psi_i
                          +\sum_{i\in\Pa} W(S_i).
\end{equation}
Since $g(x)\le k h_z(x)$, $\gamma_i\le\eta\le1/k$ and
$\psi_i\ge-1/2$, the middle term is at least $-F_z/2$. In particular
\begin{equation}\label{lower}
 \Phi_z(x,r)\ge\tfrac12 c^\top r+\sum_{i\in\Pa} W(S_i).
\end{equation}
At initialization, for any $z\ge0$ with $\one^\top z\le1$,
\[
 h_z(x^0)=2z+\frac{2\one}{R(k-1)},\qquad
 A_i h_z(x^0)\le3R c_i,\qquad
 B_i(x^0)\le4c_i,\qquad |\psi_i(x^0)|\le3/2 .
\]
Here $A_i\one=R(c_i-1)$ and the initial packing loads are below one.
Substitution gives
\begin{equation}\label{initial}
 \Phi_z(x^0,r^0)\le2+\frac{2n}{R(k-1)}+\frac{4m}R<3
\end{equation}
since $R\ge8mn$ and $R\ge32$.

\begin{lemma}[One step]\label{step}
Let $x,r>0$ with $P_0x\le4\one$. The next prices $q$ and scores $a'$
are positive. The next decision $y=(D(q)/a')^k$ belongs to $\X$ and
for every $z\ge0$,
\begin{equation}\label{progress}
 \Phi_z(y,q)-\Phi_z(x,r)\le\ip{w}{Az-\one}.
\end{equation}
\end{lemma}

For a feasible $z$ the right-hand side is nonpositive, since $w_i\ge0$
on packing rows and $w_i\le0$ on covering rows. By~\eqref{lower},
\eqref{initial} and $W(4)=4$, induction gives $\Phi_z<4$, so the packing
loads stay below four and $c^\top r<8$. This proves~\eqref{average} for
Algorithm~\ref{solver}. We devote the rest of the section to the lemma.

\subsection{How far can a coordinate grow?}

Write $D=D(r)$, $D'=D(q)$ and use primes for quantities at $y$.
The same tangent used in the potential gives a useful bound on $B$.
For $t\ge0$, concavity gives $g(t)\le 2t+2/(R(k-1))$ by taking the
tangent at $1/R$. Hence
\begin{equation}\label{B}
 B_i(x)\le c_i+2S_i+\frac{2(c_i-1)}{k-1}\le2(c_i+S_i).
\end{equation}

\begin{lemma}\label{move}
Under the assumptions of Lemma~\ref{step}, $q,a'>0$ and
$y\le(1+1/(32k))x$. In particular $P_0y\le5\one$ and $x,y\le5\one$.
\end{lemma}
\begin{proof}
We have $\psi_i\le15/2$, so $q_i>0$ and $r_i\ge(1-15\eta/2)q_i$.
Fix a column $j$ and write $u_j=x_j^{-1/k}$. By~\eqref{norm},
$\one^\top x\le4$, hence $u_j\ge4^{-1/k}\ge3/4$. We claim that
\[
           r_i u_j+w_i\ge(1-15\eta/2)q_i u_j
           \qquad\text{for every row }i.
\]
On packing rows this follows from $w_i\ge0$. On covering rows
$\psi_i\le3/2$, and~\eqref{B} gives
\[
 -w_i\le2\eta q_i(1+S_i)\pp{2-S_i}\le(9/2)\eta q_i\le6\eta q_i u_j .
\]
This proves the claim. Multiply by $A_{ij}$, sum over $i$ and add $u_j$
to get $a'_j\ge(1-15\eta/2)D'_j u_j>0$. By Bernoulli's inequality,
\[
 y\le(1-15\eta/2)^{-k}x\le\frac{x}{1-15k\eta/2}
                        \le(1+8k\eta)x . \qedhere
\]
\end{proof}

\subsection{The change in the potential}

Let $\delta=h_y(x)-g(y)\ge0$ be the error in the tangent approximation,
and put $\dist_i=A_i\delta$. Since $a'-a=A^\top w$,
\begin{align*}
 F_z(y,q)-F_z(x,r)
   &=\ip{w}{A(z-y)}+\ip{q-r}{B(y)}-\ip D\delta .
\end{align*}
Indeed, expand $h_z(x)=g(y)+\delta+(z-y)\odot u(x)$ and use
$D'-D=A^\top(q-r)$. Here
\begin{equation}\label{cost}
 \ip D\delta=\one^\top\delta+\sum_i r_i\dist_i .
\end{equation}
We use $\one^\top\delta$ for the packing penalty and $\sum_i r_i\dist_i$
for the remaining terms.

Suppress the row index and write $\Delta=S'-S$,
$E=\psi'-\psi-\dot\psi\Delta$. Adding the changes of the two remaining
terms in~\eqref{pot} and using $q-r=\gamma q\psi$ gives
\begin{equation}\label{change}
 \Phi_z(y,q)-\Phi_z(x,r)-\ip w{Az-\one}
 =-\ip D\delta+\sum_i\gamma_i q_i\mathcal E_i
              +\sum_{i\in\Pa}\mathcal W_i ,
\end{equation}
where
\begin{align}
 \mathcal E
   &=(\psi+\psi')B'-(1-\gamma\psi)B\psi-B\dot\psi(S'-1) \notag\\
   &=B\big(E-\tfrac12(v-1)^2+\gamma\psi^2\big)
           +(\psi+\psi')(B'-B), \label{residual}\\
 \mathcal W&=W(S')-S'W(S). \label{penalty}
\end{align}
The second equality in~\eqref{residual} uses~\eqref{slack}. It
explains the middle term in the potential. Its contribution of
$B(\psi'-\psi)$ cancels the linear term $-B\dot\psi\Delta$ up to
the Taylor remainder $BE$.

\subsection{Two estimates for a single row}

Put $\beta^2=2kc\,\dist$ for the row under consideration. We will use
\begin{equation}\label{roots}
 \sqrt c\,|\sqrt{S'}-\sqrt S|\le\beta,\qquad
          |\sqrt{B'}-\sqrt B|\le\beta .
\end{equation}
For a scalar coordinate pair $x,y>0$, set $t=y/x$. The arithmetic--geometric
mean inequality $(k-1)t+2t^{\alpha/2}\ge(k+1)t^\alpha$ gives
\[
 (k-1)\big(h_y(x)-g(y)\big)\ge(y^{\alpha/2}-x^{\alpha/2})^2 .
\]
On $[0,5^{\alpha/2}]$ the derivative of $v\mapsto v^{1/\alpha}$
is at most $5^{1/(2k)}/\alpha$. Its square times $k-1$ is at most
$k5^{1/k}/\alpha\le2k$ for $k\ge5$. Thus
$(\sqrt y-\sqrt x)^2\le2k(h_y(x)-g(y))$.
Apply the reverse triangle inequality to the vectors with coordinates
$\sqrt{A_{ij}x_j}$ and $\sqrt{A_{ij}y_j}$ for the first bound
in~\eqref{roots}. For the second, replace $x,y$ by $g(x),g(y)$,
append $\sqrt c$ to each vector and use $(k-1)/\alpha=k$.

\begin{lemma}\label{row}
Every row satisfies $\mathcal E\le1024kc\,\dist$.
\end{lemma}
\begin{proof}
We first show
\begin{equation}\label{taylor}
 BE\le100\beta^2,\qquad \sqrt B\,|v'-v|\le15\beta .
\end{equation}
If $S\le4$, Lemma~\ref{move} gives $S'\le5$. Hence
$\sqrt c\,|\Delta|\le2\sqrt5\beta$ by~\eqref{roots} and $B\le10c$
by~\eqref{B}. Use $|v'-v|\le|\Delta|$ and $E\le\Delta^2/2$
by the Lipschitz bound on $\dot\psi$.
If $S>4$, the row is covering and $v=0$. Both left-hand sides
vanish for $S'\ge2$. For $S'<2$ we have $\beta\ge\sqrt{cS}/4$,
$B\le(5/2)cS$, $v'\le2$ and $E=(v')^2/2$, proving~\eqref{taylor}
also in this case.

Let $\xi=\sqrt B\,|v-1|$ and $L=\psi+\psi'$.
Since $0\le v\le4$ and $0\le v'\le5$, we have $|L|\le20$ and
$|L|\le5(|v-1|+|v'-v|)$ by writing $L=2\psi+(\psi'-\psi)$.
Using~\eqref{roots} and~\eqref{taylor},
\[
 |L(B'-B)|\le (2|L|\sqrt B+20\beta)\beta
 \le 10\xi\beta+170\beta^2\le \xi^2/4+270\beta^2 .
\]
Also $\gamma B\psi^2=\gamma(v+1)^2\xi^2/4\le\xi^2/16$.
The negative term $-\xi^2/2$ in~\eqref{residual} absorbs both
multiples of $\xi^2$. Thus $\mathcal E\le370\beta^2\le1024kc\,\dist$.
\end{proof}

\begin{lemma}\label{wall}
Every packing row satisfies $\mathcal W\le4\dist/R$.
\end{lemma}
\begin{proof}
If $S'\le2$ or $S'\le S$, then $\mathcal W\le0$. Otherwise
$0<\Delta\le1/(8k)=:\theta$ by Lemma~\ref{move}.
Use $\pp{S'-2}\le\pp{S-2}+\Delta$ and convexity of $t^{4k}$ with
weights $1-\theta$ and $\theta$. This gives
\[
 W(S')\le\frac{W(S)}{(1-\theta)^{4k-1}}
           +\frac{4\theta}{R^4}\left(\frac{\Delta}{\theta}\right)^{4k}
         \le 2W(S)+\frac{32k}{R^4}\Delta^2 ,
\]
where $(1-\theta)^{1-4k}\le e^{1/2}<2$. By~\eqref{roots},
$\Delta^2\le40k\dist$. Since $320k^2\le R^3$ for $k\ge5$, the last
term is at most $4\dist/R$. Now use $S'>2$ in~\eqref{penalty}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{step}]
Lemma~\ref{move} gives positivity and $y\in\X$. Since
$q_i\le(5/4)r_i$ and $\gamma_i c_i=\eta$, Lemma~\ref{row} yields
\[
 \sum_i\gamma_i q_i\mathcal E_i
       \le 1280k\eta\sum_i r_i\dist_i=\frac5k\sum_i r_i\dist_i\le\sum_i r_i\dist_i .
\]
By Lemma~\ref{wall} and~\eqref{norm},
\[
 \sum_{i\in\Pa}\mathcal W_i\le \frac4R\sum_{i\in\Pa}\dist_i
      =\frac{4d_P}{R}\one^\top\delta\le\one^\top\delta .
\]
Together these give~\eqref{progress} by~\eqref{cost} and~\eqref{change}.
\end{proof}

\section{General inputs and proof of Theorem~\ref{thm_main}}\label{sec:general}

We return to~\eqref{eq:original}. Two transpose products identify
the variables that must be zero and those that occur in no packing
constraint. Let $\Pa_0=\{i:b_i=0\}$ and compute
\[
 t=P^\top\one_{\Pa_0},\qquad \xi_j=\sum_{i:b_i>0}P_{ij}/b_i .
\]
Set $x_j=0$ whenever $t_j>0$, as required by the zero packing bounds.
Partition the remaining columns into $F=\{j:t_j=\xi_j=0\}$
and $J=\{j:t_j=0,\ \xi_j>0\}$. The columns in $F$ are free of
packing constraints. Use one forward product $u=C\one_F$ and set
\begin{equation}\label{eq:free}
       x_j=\lambda=\max_{i:u_i>0}d_i/u_i\qquad(j\in F),
\end{equation}
taking the empty maximum to be zero. This meets every demand with $u_i>0$.

Keep the rows $\Pa=\{i:b_i>0\}$ and $\Ca=\{i:d_i>0,\ u_i=0\}$.
If $\Ca$ is empty, set $x_J=0$ and return. Otherwise feasibility
implies $J\ne\varnothing$ and $d_P=|\Pa|\ge1$. For $j\in J$ define
\begin{equation}\label{eq:scaling}
 \pi_j=\xi_j/d_P,\qquad
 A_{ij}=\begin{cases}
 P_{ij}/(b_i\pi_j) & i\in\Pa,\\
 C_{ij}/(d_i\pi_j) & i\in\Ca .
 \end{cases}
\end{equation}
Run Algorithm~\ref{solver} with $A$ and the original dimension bounds
$m,n$. Restore the remaining coordinates by setting
\begin{equation}\label{restore}
                 x_j=\frac{\bar x_j}{(1-\eps/4)\pi_j}\qquad(j\in J).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm_main}]
Each column of $P_0$ sums to $d_P$. Given a feasible $x^{\rm f}$
for~\eqref{eq:original}, take $z_j=\pi_j x_j^{\rm f}$ on $J$.
Forced variables vanish at $x^{\rm f}$ and free variables contribute
nothing to the remaining rows. This proves~\eqref{norm}.
By~\eqref{average}, $P_0\bar x\le(1+\eps/4)\one$ and
$C_0\bar x\ge(1-\eps/4)\one$. Thus~\eqref{restore} meets every remaining
demand and the packing factor is at most $(1+\eps/4)/(1-\eps/4)\le1+\eps$.

Products by $A$ and $A^\top$ each require one product by $M$ or
$M^\top$ and $O(m+n)$ further operations. It suffices to scale the
input and output vectors and to pad unused coordinates with zeros.
Including preprocessing, at most $4T+3$ products suffice. By
\eqref{eq:parameters}, $T=O(k^3/\eps)=O(\log^3(m+n)/\eps)$.

On explicit input, sort and index the nonzeros by row and column in
$O(N\log(2N))$ work. Keep only the nonempty rows and columns, using
the resulting dimensions throughout. By feasibility, every empty
covering row has zero demand. Omitted variables are zero.
Both dimensions are now at most $N$, each product costs $O(N)$ work,
and $T=O(\log^3(2N)/\eps)$. Given the lists, each product and
the maximum in~\eqref{eq:free} take $O(\log(2N))$ parallel depth by
binary reductions. The coordinate updates run in parallel.
\end{proof}

\paragraph{Early stopping.}
One may use $x^t$ in place of $\bar x$ as soon as
$\max_i\sigma_i(x^t)\le\eps/4$. The same test applies to the current average
if one accumulates loads with the same weights as decisions. Either
test uses only the products already computed.

\appendix
\section{Certifying infeasibility}\label{sec:certificate}

The comparison with every $z\ge0$ in Lemma~\ref{step} also applies
when feasibility is unknown.

\begin{corollary}\label{cor:certificate}
In the matrix--vector model, with the same asymptotic bounds as in
Theorem~\ref{thm_main}, we can return either a point satisfying its
conclusion or vectors $u_P,u_C\ge0$ with
\begin{equation}\label{eq:farkas}
 P^\top u_P-C^\top u_C\ge0,\qquad b^\top u_P-d^\top u_C<0 .
\end{equation}
\end{corollary}
\begin{proof}
A feasible $x$ would give
$b^\top u_P-d^\top u_C\ge x^\top(P^\top u_P-C^\top u_C)\ge0$,
so~\eqref{eq:farkas} certifies infeasibility.

Use Section~\ref{sec:general}. If $\Ca$ is empty we have a solution.
Suppose first that $J$ is nonempty. Accumulate $w_\Sigma$, the sum of
$w$ over completed steps. Stop before updating prices if a packing
load exceeds four, or just after a step if $c^\top q>8$.
If neither test stops the algorithm,~\eqref{average} applies.

On stopping, the current potential exceeds four for every $z\ge0$
by~\eqref{lower}. Every completed step began with packing loads at most
four. By~\eqref{initial} and~\eqref{progress},
$\ip{w_\Sigma}{Az-\one}>0$ for every $z\ge0$ with $\one^\top z\le1$.
Testing $z=0$ and the unit vectors gives $\one^\top w_\Sigma+\tau<0$
for $\tau=\norm{\pp{-A^\top w_\Sigma}}_\infty$.
We already know $A^\top w_\Sigma$ as the change in the score vector.
Set $\widehat w=w_\Sigma+(\tau/d_P)\one_{\Pa}$. Then
\[
 A^\top\widehat w=A^\top w_\Sigma+\tau\one\ge0,\qquad
 \one^\top\widehat w=\one^\top w_\Sigma+\tau<0 .
\]
Set $(u_P)_i=\widehat w_i/b_i$ on $\Pa$ and
$(u_C)_i=-\widehat w_i/d_i$ on $\Ca$, with other components zero.
These multipliers are nonnegative by the signs of $w$.
Then $b^\top u_P-d^\top u_C=\one^\top\widehat w<0$. Put
$v=P^\top u_P-C^\top u_C$. By~\eqref{eq:scaling},
$v_j=\pi_j(A^\top\widehat w)_j\ge0$ on $J$, and $v_j=0$ on $F$.
If $J$ was empty, the same conclusions hold by putting a unit
multiplier on any one row of $\Ca$ and zero elsewhere.

Finally add $\max_{j:t_j>0}\pp{-v_j}/t_j$ to every packing multiplier
on $\Pa_0$, using zero for an empty maximum. This makes $v$
nonnegative everywhere without changing the scalar inequality.
Only one extra transpose product is needed to form $v$.
\end{proof}

\section{Finite precision}\label{precision}

\begin{proposition}\label{prop:bit}
For rational inputs and $\eps$ with $b_0$-bit numerators and
denominators, Theorem~\ref{thm_main} admits an implementation with
$O(b_*)$ bits per number, where
\[
  b_*=b_0+32+\lceil\log_2((m+n+1)/\eps)\rceil,\qquad U=2^{b_*}.
\]
It suffices to query the original matrix and its transpose with dyadic
vectors of infinity norm at most one, receiving entrywise absolute
accuracy $U^{-C}$ for a sufficiently large absolute constant $C$.
The product count is asymptotically unchanged. On explicit sparse
input the bit work is $O((N/\eps)\log^3(2N)\operatorname{poly}(b_*))$.
\end{proposition}

\begin{proof}
Use the parameters in~\eqref{eq:parameters}.
In the reduction, positive entries lie in $[U^{-1},U]$, so the zero
tests on nonnegative sums can use accuracy $U^{-4}$ and threshold
$U^{-3}$. Assign $U^2$ to each free variable. Replace the exact packing
column mean by a dyadic $\pi_j$ between half the mean and the mean.
This uses $O(b_*)$ bits since a positive mean is at least $U^{-3}$.

Analyze the exact matrix $A$ defined by these scalings. Its row and
column sums are at most $U^7$. The packing column sums now lie in
$[d_P,2d_P]$. Thus $\one^\top z\le1$ still holds for a feasible $z$
and every initial packing load is at most $2mn/R$. We still have
$\one^\top x\le4$ when $P_0x\le4\one$, and in Lemma~\ref{step} we use
$\frac4R\sum_{i\in\Pa}\dist_i\le(8d_P/R)\one^\top\delta\le\one^\top\delta$.
All the estimates of Section~\ref{sec:analysis} therefore apply.

\paragraph{Rounding the state.}
At stored scores $a$ and prices $r$, interpret $D=\one+A^\top r$
and $x=(D/a)^k$ exactly. We measure the error of one step from this
state. Use an absolute tolerance $\nu=U^{-C_1}$ for a sufficiently
large constant $C_1$. Round each new score within $\nu$ of its exact
value and each new price upwards by at most $\nu$. Also round the
initial prices upwards, taking $x^0=\one/R$ with the corresponding
implicit scores $2D(r^0)$. For the stored prices we still have
\[
        r_i^0\ge1/(R^2c_i),\qquad \log(q_i/r_i)\ge\gamma_i\sigma_i(x).
\]
This holds even if the exact new price is much smaller than $\nu$.

Fix a feasible $z$. Suppose $\Phi_z<4$ before a step. Then
$P_0 x<4\one$ and $c^\top r<8$. At the exact new state,
Lemma~\ref{move} gives $a'_j/D'_j\ge5^{-1/k}>1/2$.
Each $|w_i|\le5$ by~\eqref{B} and $q_i\le2r_i$, since covering
rows with $S_i\ge2$ contribute zero. Thus all scores are polynomially
bounded in $U$, even over $T\le U^4$ steps.

Along the segment from the exact to the rounded new state, $D$ changes
by at most $U^7\nu$ in each coordinate. Hence $a\ge\one/3$ and
$D/a\le3\one$ for small enough $\nu$. Express $x,g(x),h_z(x)$ using
$(D/a)^k,(D/a)^{k-1}$ and $a/D$. Since $3^k=U^{O(1)}$, the powers
and their derivatives are polynomially bounded. Thus all loads
change by at most $U^{O(1)}\nu$. In particular the packing loads
stay below six along the segment, so the penalty derivative is at most
$4k\,2^{4k}=U^{O(1)}$. All remaining derivatives in~\eqref{pot} are
polynomially bounded as well. Choose $C_1$ so that rounding changes
the potential by at most $U^{-6}$ per step and at initialization.
By~\eqref{initial} and Lemma~\ref{step}, induction gives
$\Phi_z\le3+(T+1)U^{-6}<4$.

\paragraph{Implementation.}
Each scaled product uses one oracle call. All diagonal scalings and
query magnitudes are polynomial in $U$. Divide each query by a fixed
sufficiently large power of $U$ and undo this scaling on the result.
Rounding the query to a dyadic vector also incurs only polynomial
amplification, since the row and column sums of $M$ are at most $U^2$.
The divisors $a_j,c_i$ and $1-\gamma_i\psi_i$ stay bounded away from
zero. Compute the powers by successive multiplications by the base,
evaluating $W$ only on packing rows. The rounded bases have magnitude
at most four, so each local error is amplified by at most
$4^{4k}=U^{O(1)}$ in these multiplications. This uses $O(k)=O(b_*)$
operations per power. A dyadic grid of spacing $U^{-C_2}$ and a large
enough oracle exponent $C$ therefore suffice. For prices compute to
within $\nu/4$ and add $\nu/2$. On explicit input, round entries on
a finer grid and sum dyadic products exactly. These operations need
$O(b_*)$ bits per number and polynomial bit work in $b_*$.

The one-sided price errors preserve~\eqref{average} for the interpreted
decisions. Compute their average and then the restored coordinates to
absolute accuracy $U^{-12}$, rounding upwards at both stages.
This only increases covering loads. By the row sum bounds, the extra
packing load in normalized units is at most $3U^{-5}$, within the slack
in $(1+\eps/4)/(1-\eps/4)<1+\eps$.
\end{proof}


\begingroup
\small
\begin{thebibliography}{13}
\setlength{\itemsep}{2pt}
\bibitem{young_parallel}
Neal E. Young.
Sequential and parallel algorithms for mixed packing and covering.
FOCS, pp.~538--546, 2001.
\href{https://doi.org/10.1109/SFCS.2001.959930}{doi:10.1109/SFCS.2001.959930}.
\href{https://arxiv.org/abs/cs/0205039}{arXiv:cs/0205039}.

\bibitem{koufogiannakis_young}
Christos Koufogiannakis and Neal E. Young.
A nearly linear-time PTAS for explicit fractional packing and covering linear programs.
Algorithmica 70, pp.~648--674, 2014. Preliminary version in FOCS 2007.
\href{https://doi.org/10.1007/s00453-013-9771-6}{doi:10.1007/s00453-013-9771-6}.

\bibitem{young}
Neal E. Young.
Nearly linear-work algorithms for mixed packing/covering and facility-location linear programs.
2014. \href{https://arxiv.org/abs/1407.3015}{arXiv:1407.3015}.

\bibitem{allen_zhu_orecchia}
Zeyuan Allen-Zhu and Lorenzo Orecchia.
Nearly-linear time positive LP solver with faster convergence rate.
STOC, pp.~229--236, 2015.
\href{https://doi.org/10.1145/2746539.2746573}{doi:10.1145/2746539.2746573}.
\href{https://arxiv.org/abs/1411.1124}{arXiv:1411.1124}.

\bibitem{wang_rao_mahoney}
Di Wang, Satish Rao, and Michael W. Mahoney.
Unified acceleration method for packing and covering problems via diameter reduction.
ICALP, LIPIcs 55, article 50, 2016.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2016.50}{doi:10.4230/LIPIcs.ICALP.2016.50}.

\bibitem{mahoney_rao_wang_zhang}
Michael W. Mahoney, Satish Rao, Di Wang, and Peng Zhang.
Approximating the solution to mixed packing and covering LPs in parallel
$\widetilde O(\varepsilon^{-3})$ time.
ICALP, LIPIcs 55, article 52, 2016.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2016.52}{doi:10.4230/LIPIcs.ICALP.2016.52}.

\bibitem{chekuri_quanrud}
Chandra Chekuri and Kent Quanrud.
Randomized MWU for positive LPs.
SODA, pp.~358--377, 2018.
\href{https://doi.org/10.1137/1.9781611975031.25}{doi:10.1137/1.9781611975031.25}.

\bibitem{sherman}
Jonah Sherman.
Area-convexity, $\ell_\infty$ regularization, and undirected multicommodity flow.
STOC, pp.~452--460, 2017.
\href{https://doi.org/10.1145/3055399.3055501}{doi:10.1145/3055399.3055501}.

\bibitem{boob_sawlani_wang}
Digvijay Boob, Saurabh Sawlani, and Di Wang.
Faster width-dependent algorithm for mixed packing and covering LPs.
NeurIPS 32, 2019.
\href{https://papers.neurips.cc/paper_files/paper/2019/hash/791d3a0048b9c200dceca07f99ddd178-Abstract.html}{NeurIPS proceedings}.
Full version, \href{https://arxiv.org/abs/1909.12387}{arXiv:1909.12387}.

\bibitem{quanrud}
Kent Quanrud.
Nearly linear time approximations for mixed packing and covering problems without data structures or randomization.
SOSA, pp.~69--80, 2020.
\href{https://doi.org/10.1137/1.9781611976014.11}{doi:10.1137/1.9781611976014.11}.

\bibitem{objois_vladu}
Etienne Objois and Adrian Vladu.
Adaptive sparsification for linear programming.
ESA, LIPIcs 388, article 40, 2026.
\href{https://doi.org/10.4230/LIPIcs.ESA.2026.40}{doi:10.4230/LIPIcs.ESA.2026.40}.

\bibitem{diakonikolas_kornowski}
Jelena Diakonikolas and Guy Kornowski.
Nearly-tight oracle complexity of packing and covering linear programs.
2026. \href{https://arxiv.org/abs/2611.30805}{arXiv:2611.30805}.

\bibitem{mertikopoulos_et_al}
Panayotis Mertikopoulos, Bruno Lecouat, Houssam Zenati, Chuan-Sheng Foo,
Vijay Chandrasekhar, and Georgios Piliouras.
Optimistic mirror descent in saddle-point problems: Going the extra (gradient) mile.
ICLR, 2019.
\href{https://arxiv.org/abs/1807.02629}{arXiv:1807.02629}.

\end{thebibliography}
\endgroup
\end{document}